\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=30mm]{geometry}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Complexity of algebraic-base expansions, algebraic independence, and Mahler's 3/2 problem},
  pdfauthor={Shiwei Chen},pdfsubject={Number theory}}
\newtheorem{mainthm}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\newtheorem{example}[lemma]{Example}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\U}{\mathcal U}
\newcommand{\W}{\mathcal W}
\newcommand{\cE}{\mathcal E}
\newcommand{\hpr}{h_{\rm pr}}
\newcommand{\ha}{h_{\rm aff}}
\newcommand{\llog}{\boldsymbol\ell}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\supp}{supp}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\string:#1}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\rstation}[1]{\href{https://rstation.ai/problems/collatz/papers/#1/v1}{rStation, Collatz #1, v1}}
\begin{document}

\title[Complexity of algebraic-base expansions]
  {Complexity of algebraic-base expansions, algebraic independence,
   and Mahler's \(3/2\) problem}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\date{December 18, 2026}

\begin{abstract}
Let \(\beta>1\) be a real algebraic number. We show that the greedy
\(\beta\)-expansion of every real algebraic number is either eventually
periodic or has a number of distinct blocks of length \(n\) that grows
faster than any multiple of \(n\). The main tool is a transfer
principle: a vector-valued digit series whose complexity ratio is
bounded along a subsequence satisfies the same polynomial relations at
every place where its argument is contracting. In particular, the
parity word of \(z\mapsto\lceil3z/2\rceil\) has superlinear complexity
for every positive integer seed. At jointly multiplicatively
independent algebraic arguments contracting at a common place,
transcendental values of series of linear factor complexity are
algebraically independent; in particular, no irrational real number
admits bounded-digit expansions of linear complexity in two
multiplicatively independent rational bases. Finally, we prove that
the number of Mahler's \(Z\)-numbers up to \(X\) is
\(O(X^{\log_2(3/2)-\eta})\) for an explicit \(\eta>0\); the saving
already holds for the finite test that their integer parts must pass.
\end{abstract}
\maketitle

\section{Introduction}

A repetition early in a digit expansion yields a good periodic
approximation, and the classical strategy is to show that algebraic
numbers admit no such approximations. In base \(3/2\), however,
agreement through \(l\) digits gives a real error of size
\(O((2/3)^l)\), while clearing denominators in the corresponding
polynomial can cost a factor \(3^l\). The missing factor \(2^{-l}\) is
the size of \((2/3)^l\) at the prime \(2\). To exploit it, one must
first know what the digit series represents \(2\)-adically; this is the
content of Theorem~\ref{thm:transfer}.

For a finite or infinite word \(a\) let \(P_a(n)\) count the distinct
strings of \(n\) consecutive letters contained in \(a\). We call
\(P_a(n)=O(n)\) linear complexity and \(P_a(n)/n\to\infty\)
superlinear complexity. Much of the paper works under the hypothesis
\(\liminf_n P_a(n)/n<\infty\), which is weaker than linear complexity
and is precisely the negation of superlinear complexity.

Let \(K\) be a number field. At a place \(u\) above \(p\), including
infinity, raise the usual absolute value extending that of \(\Q_p\)
to the power \([K_u:\Q_p]/[K:\Q]\). We write \(|\cdot|_u\) for the
result and \(h\) for absolute logarithmic height. For \(x\in K^\times\)
put
\[
 S_x=\{u:|x|_u<1\},\qquad \lambda_u=-\log|x|_u\quad(u\in S_x).
\]
We assume \(S_x\ne\varnothing\). Fix a finite alphabet
\(\A\subset K^b\). For a word over \(\A\) put
\[
 F_u(a)=\sum_{j\ge0}a_j x^j\in K_u^b\quad(u\in S_x).
\]
For a finite word we sum up to \(|a|-1\) and write \(F(a)\in K^b\).
All digits, coefficients and parameters are taken under the given
embedding at each place. For instance, in a quadratic field a
change of real embedding acts on the coefficients of a relation
as well as on the argument of the series.

\begin{mainthm}[Relations at contracting places]\label{thm:transfer}
If \(a\) is infinite and \(\liminf P_a(n)/n<\infty\), the ideals
\[
 \ker\bigl(K[\mathbf Z]\longrightarrow K_u,\quad
                 \mathbf Z\longmapsto F_u(a)\bigr)
\]
are the same for all \(u\in S_x\). The assertion holds over every
fixed finite extension of \(K\), with its own places. If one coordinate
at one contraction is algebraic, that coordinate is the image of a
single element of \(K\) at every contraction.

More precisely, fix \(K,x,\A\), distinct \(v,w\in S_x\), \(A>0\)
and \(G\in K[\mathbf Z,\mathbf Y]\). Put \(d=\max(1,\deg G)\).
There is an \(L>0\) such that for every fixed \(C\ge1\) and every
sufficiently large \(n\) the following holds. For every word \(a\)
of length at least \(n\) with \(P_a(n)\le Cn\), and every
\(y\in K^{\#\mathbf Y}\) with \(h(y_i)\le ACn\), the two inequalities
\begin{equation}\label{eq:separate}
 |G(F_w(a),y)|_w\ge e^{-ACn},\qquad
 |G(F_v(a),y)|_v\le e^{-LC^{2d+1}n}
\end{equation}
cannot hold together. Infinite words are allowed.
\end{mainthm}

The rates \(\lambda_u\) may coincide. When \(S_x\) is a singleton the
separation statement is empty, but the last assertion of the theorem
still has content, because the descent passes through the places of a
finite extension of \(K\). Uniform constants in \eqref{eq:separate}
cannot be expected over arbitrary finite extensions if the absolute
values of \(K\) are extended without renormalization; see
Example~\ref{ex:field}.

For example, \(x=2/\sqrt5\) in \(\Q(\sqrt5)\) has two real
contractions of equal weight and one at 2, which is inert by
\(T^2-T-1\bmod 2\). Let \(a\) and \(b\) be the indicator words of the
integers whose binary digits \(1\) occupy only even, respectively only
odd, positions. In
aligned blocks of length \(4^k\) each coordinate is either zero
throughout or a copy of its initial block. Taking \(4^k\) least
with \(4^k\ge n\) gives at most \(16\cdot4^k\) joint factors by
counting two adjacent blocks and an offset. Splitting the bits
uniquely gives \((1-x)F(a)F(b)=1-x^{4^k}\) for the sums truncated
before \(4^k\), hence the same limiting relation at all three places.

For real \(\beta>1\) and \(0\le t\le1\) put
\(T(t)=\beta t-\floor{\beta t}\). We take the greedy digits
\(a_j=\floor{\beta T^j(t)}\), so that
\(t=\sum_{j\ge0}a_j\beta^{-j-1}\). This is the purely fractional
convention also at \(t=1\).

\begin{mainthm}[Greedy expansions]\label{thm:greedy}
For every real algebraic \(\beta>1\) and every real algebraic
\(t\in[0,1]\), the greedy expansion of \(t\) in base \(\beta\)
is eventually periodic or has superlinear complexity.
\end{mainthm}

Neither a sign, nor a finite integer part, nor a rescaling of the input
by a power of \(\beta\) affects the conclusion. In a rational base
\(p/q>1\) we obtain more: \emph{every} representation of a real
algebraic irrational by a bounded sequence of integer digits has
superlinear complexity. Moreover, for coprime \(p>q>1\) and every
positive integer seed, the residues modulo \(q\) of the orbit of
\(z_{j+1}=\ceil{pz_j/q}\) form a word of superlinear complexity. Both
statements are proved in Section~\ref{sec:digits}.

\begin{mainthm}[Independent arguments]\label{thm:indep}
Let \(x_1,\ldots,x_l\in K^\times\) be jointly multiplicatively
independent, and let \(|x_i|_v<1\) for every \(i\) at one place \(v\).
Let \(a^{(i)}\) be words over finite subsets of \(K\). Suppose that
\[
 P_{a^{(i)}}(n)=O(n)\quad(1\le i\le l),\qquad
 \alpha_i=\sum_{j\ge0}a^{(i)}_j x_i^j\in K_v.
\]
If each \(\alpha_i\) is transcendental, the \(\alpha_i\) are
algebraically independent.
\end{mainthm}

Joint multiplicative independence means that \(\prod_i x_i^{e_i}=1\)
with \(e_i\in\Z\) forces \(e_i=0\) for all \(i\). The bound
\(P_{a^{(i)}}(n)=O(n)\) is required for \emph{all} large \(n\). If the
complexity bounds are known only along a common subsequence of lengths,
the argument still gives a necessary condition for dependence in terms
of exceptionally small polynomial values (Proposition~\ref{prop:sparse});
bounds along separate subsequences would not suffice, since these need
not share any lengths.

For the last theorem put \(\gamma=3/2\), \(\kappa=\log_2\gamma\).
Mahler called \(\xi>0\) a \(Z\)-number if
\(\{\xi\gamma^j\}<1/2\) for every \(j\ge0\). Let \(\W_N\) be the
set of length-\(N\) greedy prefixes in base \(\gamma\) from \([0,1)\).
For \(z_0\) a positive integer let \(d_j=z_j\bmod 2\), where
\(z_{j+1}=\ceil{3z_j/2}\).

\begin{mainthm}[Mahler's counting problem]\label{thm:mahler}
There is a fixed integer \(J\ge1\) such that, with
\[
 m=\ceil{\frac{\log_2 X}{2J-1}},\qquad N=2Jm,\qquad
 \eta=\frac{\log_2(4/3)}{2(2J-1)}>0,
\]
every interval of length \(X\ge2\) contains \(O(X^{\kappa-\eta})\)
positive integer seeds for which \(d_0\cdots d_{N-1}\in\W_N\).
In particular the number of \(Z\)-numbers up to \(X\) is
\(O(X^{\kappa-\eta})\). One may take \(J=536780245200\); the implied
constants are ineffective.
\end{mainthm}

Every \(Z\)-number has an integer part satisfying the condition on the
prefix (Section~\ref{sec:mahler}); whether a single \(Z\)-number exists
remains open. The proof of Theorem~\ref{thm:mahler} is independent of
the first three theorems: since the number of admissible words grows
exponentially, superlinear complexity alone gives no information here.

\subsection{Earlier work on expansions}
Adamczewski and Bugeaud \cite[Theorems 1 and 1A]{AB1} proved
superlinear complexity for algebraic irrationals in integer bases and
obtained the Pisot and Salem result outside \(\Q(\beta)\). Their
paper on beta-shifts \cite[Theorems 1--3]{AB2} treats general
algebraic bases. In particular, writing \(M(\beta)\) for the Mahler
measure of the primitive minimal polynomial, their greedy theorem
gives bounded complexity or \(\liminf P(n)/n>c\) when
\[
             \frac{\log M(\beta)}{\log\beta}<1+\frac1c .
\]
This already gives Theorem~\ref{thm:greedy} when \(M(\beta)=\beta\),
including inputs in the base field. For reduced \(p/q\), \(q>1\),
the condition reads \(c<\log(p/q)/\log q\). Theorem~\ref{thm:transfer}
allows the periodic approximation to use the full height of the
base, removing this restriction.

Bugeaud and Kim \cite{BKrep} relate first repetitions to Diophantine
approximation. Nguyen \cite[Theorem A]{Ng} gives a criterion using
a refined repetition exponent at a specified place. Stronger
transcendence conclusions under hypotheses on the word are known
for Sturmian and morphic expansions and for certain substitutions
\cite{LOW,KL,SS}. Our hypothesis on a word controls only the number
of factors at the indicated lengths.

For the ordinary expansions of one irrational in two multiplicatively
independent integer bases, Bugeaud and Kim \cite[Theorem 1.3]{BK}
proved \(P_1(n)+P_2(n)-2n\to\infty\). Corollary~\ref{cor:twobases}
gives \(\limsup_n (P_1(n)+P_2(n))/n=\infty\), for arbitrary bounded
integer digits and rational bases. These statements have different
quantifiers. For irrational real numbers automatic in their
respective integer bases, Adamczewski and Faverjon
\cite[Theorems 1.1 and 2.2--2.3]{AF} proved algebraic independence
when the bases are jointly multiplicatively independent. Their addendum
\cite[Theorems A.1 and A.2]{AFadd} allows pairwise independence
there. See also their linear disjointness theorem for algebras of
Mahler values \cite{AFdis} and their Liouville inequality
\cite{AFliou}. Theorem~\ref{thm:indep} assumes no functional equations.
For independence criteria involving non-lacunary series at a single
Pisot or Salem base see Kaneko, Oshima and Tsurumaki \cite{KOT}.

\subsection{Outline of the proofs}
To prove Theorem~\ref{thm:transfer} we first write a finite digit sum as
a sum of powers of \(x\) times a short list of coefficients; the number
of summands may be large, but the number of distinct coefficients is
not. We then shift one small value many times to produce enough linear
forms for the Subspace Theorem, using a lower bound at a second place to
control which coordinates the new forms replace.

For several arguments the shifts form a lattice on each finite support.
Two estimates, in Sections~\ref{sec:series} and~\ref{sec:change}, are
uniform in the size and rank of this support. The first controls
cancellation at the chosen place; the second bounds, at \emph{all}
places, the change in the vector of logarithms caused by eliminating
dependent coefficients, and is used twice to handle exceptionally good
polynomial approximations.

For Theorem~\ref{thm:mahler} we estimate the Fourier transform of the
admissible residues modulo \(2^N\). Switching three digits produces
cancellation at large phases, and the Subspace Theorem separates
frequencies on each of several consecutive windows of indices, which
allows the Fourier estimates to be summed. Earlier counting results are
discussed in Section~\ref{sec:mahler}. The only conditional result, a
rate of growth for complexity, is confined to
Section~\ref{sec:effective}.

\section{Finite words and separation of values}\label{sec:transfer}

\subsection{Heights and linear forms}
For a nonzero vector \(Z\in K^r\) write
\[
 \norm{Z}_u=\max_i |Z_i|_u,\qquad
 \hpr(Z)=\sum_u\log\norm{Z}_u,\qquad
 \ha(Z)=\hpr(1,Z).
\]
Thus \(h(z)=\ha(z)\) for a scalar, and
\(|\log|z|_u|\le h(z)\) for \(z\ne0\). Let \(\Sigma\) be a finite
set of places containing the infinite ones. For \(r\) independent
\(K\)-linear forms \(L_{i,u}\) at each \(u\in\Sigma\) set
\begin{equation}\label{eq:budget}
 \B(Z)=\sum_{u\in\Sigma}\sum_{i=1}^r\log |L_{i,u}(Z)|_u
                 +r\sum_{u\notin\Sigma}\log\norm{Z}_u .
\end{equation}
We use \(\log 0=-\infty\). By the number field Subspace Theorem
\cite[Theorem E]{AB2}, for fixed forms, \(r\ge2\) and \(\eps>0\),
the points with \(\B(Z)<-\eps\hpr(Z)\) lie in finitely many proper
\(K\)-subspaces. Indeed the log of the product of the forms divided
by the local norms is \(\B(Z)-r\hpr(Z)\). Equivalent norms at infinity
cost a bounded factor, absorbed by decreasing \(\eps\) and using
Northcott's theorem at bounded height. In dimension one \(\B(Z)\)
is constant by the product formula. For the coordinate forms alone
\(\B(Z)\ge0\) in every dimension, again by the product formula.
The last term of \eqref{eq:budget} allows denominators outside
\(\Sigma\).

\subsection{A finite factor graph}
The following construction uses the finite walk, short returns and
subtraction of periodic tails in Lyapunov Weaver
\cite[\S\S3--8]{Weaver}. We give details to distinguish the number of
different coefficients from the number of their occurrences.

\begin{lemma}\label{lem:compress}
Let \(|a|\ge n\ge2\) with \(a\) finite and \(P_a(n)\le Cn\),
\(C\ge1\). There is an identity
\begin{equation}\label{eq:compress}
             F(a)=\sum_j x^{s_j} Y_{\tau_j},\qquad s_j\in\Z_{\ge0},
\end{equation}
with \(O(C)\) possible vectors \(Y_i\) and \(O(C^2)\) starts \(s_j\),
counted with multiplicity, in each interval of length \(n\).
Each coordinate of \(Y_i\) has height \(O(Cn)\) and bounded absolute
value at each \(u\in S_x\). The constants depend only on \(K,x,\A\).
The starts can be chosen independently of \(x\).
\end{lemma}

\begin{proof}
Write \(P=P_a\). For \(m<n\), at most \(n-m\) terminal starts fail
to extend to an \(n\)-block, so \(P(m)\le P(n)+n-m\).
Telescoping the differences \(P(m+1)-P(m)\) for
\(\ceil{n/2}\le m<n\) gives an \(m\) in this range with difference at
most \(3C\).

Use length-\(m\) factors as vertices and length-\((m+1)\) factors as
directed edges from prefix to suffix. The word traces a walk.
Mark its initial and terminal vertices and each vertex with at least
two outgoing edges. At most one vertex has no successor, so the number
of marks is at most \(B=\ceil{3C}+3\). A path between consecutive
visits to marks is determined by its first edge. A repeated interior
vertex would force a cycle with no exit. Thus each path has at most
\(P(m)\) edges, even when its endpoints coincide. Reading the first
letter at each departure gives \(O(C)\) types of blocks. At the end
of the walk append the last \(m\) letters.

Call a path short if it has fewer than \(m/(4B)\) edges. In a run
of at least \(2B\) short paths consider each window of \(B\) paths.
Its \(B+1\) visits contain two to the same mark, say at \(a_0\)
and \(a_0+d\), with \(0<d<m/4\). The letters on
\([a_0,a_0+d+m)\) agree with a doubly infinite periodic word of
period \(d\). Two consecutive windows give intervals overlapping in
more than \(m/2\) letters, since the combined \(B+1\) paths have
total length less than \(m/2\). Two periodic words of periods \(d,e\)
agreeing for \(d+e\) consecutive positions agree everywhere. Indeed
the shift by \(e\) preserves the first word at every residue modulo
\(d\), after which agreement for \(e\) positions suffices.
Consequently the periodic words along the run coincide.

Take the selected return start \(s\) in the first window and
the selected return start \(t\) in the last. These cuts occur in
order. Keep the at most \(2B\) paths outside them in the run and
write the contribution between the cuts as
\[
         x^s \Pi_s-x^t \Pi_t,\qquad
         \Pi_i=\frac{F(D_i)}{1-x^{|D_i|}},
\]
where \(D_i\) is a period read at the phase of the cut \(i\).
This subtraction is valid for every distance \(t-s\). Each marked
vertex determines at most one such periodic continuation, since its
\(m\) letters suffice for the same overlap argument. Including both
signs leaves \(O(C)\) coefficients. Keep runs of fewer than \(2B\)
short paths intact as individual path terms.

Starts of paths which are not short are at least \(m/(4B)\) apart.
An interval of length \(n\) therefore contains \(O(B)\) such starts
and meets starts in \(O(B)\) short runs. Each run contributes at
most \(2B+2\) starts. This proves the local bound, including the
terminal block.

For a length-\(k\) block \(D\), take at each place the maximum of 1
and the absolute values of all alphabet coordinates. These maxima
are 1 almost everywhere. The local triangle bounds give, coordinate
by coordinate,
\[
 h(F(D)_i)\le k h(x)+O(1+\log k),\qquad
 h((1-x^k)^{-1})\le k h(x)+\log 2 .
\]
Here \(k\le P(m)+m=O(Cn)\). The finite and periodic sums are
uniformly bounded at a contraction by the geometric series.
\end{proof}

\subsection{A family of shifts}
We prove the finite assertion of Theorem~\ref{thm:transfer} first.
It suffices to use integral \(C\), since \(\ceil C\le2C\) and we
can enlarge \(L\). Suppose that both inequalities in
\eqref{eq:separate} hold at arbitrarily large \(n\) for this \(C\).
Constants below may depend on the fixed data of the theorem.
For the moment we keep track of their dependence on \(C\).

All products of at most \(d\) entries of the list in
Lemma~\ref{lem:compress} and of the parameters have height at most
\(Hn\), where \(H=B_1 C\). Their number, including 1, is at most
\(B_3 C^d\). The constants \(B_1,B_3\) are independent of \(L\).
Put
\[
 T=LC^{2d+1}/2,\qquad W=(AC+H+4)/\lambda_w,\qquad
 J_0=\ceil{B_2(T+C+1)} .
\]
In \eqref{eq:compress} retain starts below \(J_0n\). At \(u=v,w\)
the omitted sum is
\(O(C^2 e^{-\lambda_u J_0n}/(1-e^{-\lambda_u n}))\), by successive
windows of length \(n\). Telescoping the monomials in \(G\) costs at
most \(\exp(O(Cn))\), including the parameters. Choose \(B_2\)
large enough that the error in \(G\) is at most \(e^{-3Tn}\) at both
places. For \(L\) sufficiently large the resulting \(q\in K\) satisfies
\begin{equation}\label{eq:trunc}
           |q|_w\ge e^{-(AC+1)n},\qquad |q|_v\le e^{-Tn}.
\end{equation}
For the lower bound one first takes the reverse triangle inequality
in the ordinary local norm and then the normalizing power. Thus
\(q\ne0\).

Write the expanded terms as \(cY_i x^a\), with fixed coefficients
\(c\) of \(G\), now using \(Y_1,\ldots,Y_s\) for the scalar products
above. Each \(a\) is a sum of at most \(d\) members of a set of
\(k=O(J_0 C^2)\) starts below \(J_0n\), including zero. For \(i\ge0\)
let \(\cE_i\) consist of all sums using each of these \(k\) generators
from 0 to \(di\) times. Then \(\cE_i+a\subseteq\cE_{i+1}\).
Choose \(M=O_d((k+1)^2)\) with \(2^M>(dM+1)^k\), possible by
taking logarithms. For later use choose an integer \(D\ge10\)
bounding the total number of labelled sums through \(M\) times \(s\), the
number of expanded terms with multiplicities, the largest exponent
divided by \(n\), and \(H\). Since \(k=O_L(C^{2d+3})\) and the
exponents are at most \(dMkJ_0n\), we may take
\begin{equation}\label{eq:size}
             D=\exp\bigl(O_L(C^{2d+3}\log(C+2))\bigr).
\end{equation}
In the choice of \(L\) below we use only \(B_1,B_3,A\) and the
local rates.

Since \(C\) is fixed, pass to a subsequence fixing all labels and
orders and making each pair of labelled exponents differ by a
constant integer or diverge in distance. Group exponents by constant
difference. Let \(m_i\) count the classes meeting \(\cE_i\). Since
\(m_0=1\) and \(m_M<2^M\), some \(i<M\) satisfies
\(m_{i+1}\le2m_i\). Choose ordered representatives
\(g_1<\cdots<g_m\) in \(\cE_i\), \(m=m_i\), and representatives
\(b\) in \(\cE_{i+1}\) of all its classes. The \(m\) values
\(x^{g_j}q\) are fixed \(K\)-linear forms on the list
\[
                  Y_i x^b\qquad(1\le i\le s,\ b\text{ as above})
\]
of length at most \(2sm\). Indeed a difference \(g_j+a-b\) within
one class contributes a fixed power of \(x\), possibly negative.

\subsection{Choosing the coordinates to replace}
Since \(K\) is countable, a diagonal subsequence makes every fixed
\(K\)-linear relation on the list either eventually true or eventually
false. Choose a basis \(Z_1,\ldots,Z_r\) from the list modulo eventual
relations. Thus all other entries are fixed linear combinations of
the basis for large indices. We have \(1\le r\le2sm\), and each
basis entry is eventually nonzero. Write \(Z_\ell=Y_{i(\ell)}x^{b_\ell}\).
Let the rows of a matrix represent the forms \(x^{g_j}q\) in this
basis.

For each \(j\le m\) the first \(j\) rows have rank \(j\) on the
columns with
\begin{equation}\label{eq:pivot}
                         b_\ell\le g_j+Wn .
\end{equation}
Otherwise fix the membership pattern on a subsequence and take a
nonzero fixed linear combination \(c_1,\ldots,c_j\) annihilating
those columns. At \(w\) its value is \(q\sum_{a\le j}c_a x^{g_a}\).
The first nonzero term dominates in the sum, since the gaps between
representatives tend to infinity. By \eqref{eq:trunc} the log absolute
value is at least
\[
                -\lambda_w g_j-(AC+1)n+O(1).
\]
The remaining columns give an upper bound
\[
 -\lambda_w g_j+(H-\lambda_w W)n+O(1)
               =-\lambda_w g_j-(AC+4)n+O(1),
\]
a contradiction. Scan the columns of the entire matrix in order of
increasing exponent, retaining a column each time the rank increases.
The \(m\) resulting pivots \(p_j\) satisfy \(b_{p_j}\le g_j+Wn\),
because the full matrix on each segment \eqref{eq:pivot} has rank
at least \(j\).

\subsection{Applying the Subspace Theorem}
Take \(\Sigma\) to contain all infinite places and all places where
\(x\) is not a unit. At \(v\) replace the \(m\) pivot coordinate
forms by the shifted forms. The new forms together with the untouched
coordinates are independent by the pivot determinant. Elsewhere in
\(\Sigma\) keep the coordinate forms.

Before replacement the first sum of \eqref{eq:budget} is at most
\(rHn\) because the powers of \(x\) have product 1 over \(\Sigma\).
The outside sum with its multiplicity is at most \(rsHn\), since
\(\norm{Z}_u\le\prod_i\max(1,|Y_i|_u)\) there. For each replacement
the change is at most
\[
       -Tn+\lambda_v(b_{p_j}-g_j)+Hn
                     \le(-T+\lambda_v W+H)n .
\]
Here the pivot coefficient has log absolute value at least \(-Hn\).
It follows that
\begin{equation}\label{eq:negative}
       \B(Z)\le mn\bigl(2s(s+1)H-T+\lambda_v W+H\bigr)\le-mn .
\end{equation}
Indeed \(s\le B_3 C^d\), \(H=B_1 C\), so a single choice of \(L\)
works for every \(C\). No difference of local rates occurs.

Summing individual heights gives \(\hpr(Z)\le D^{O(1)}n\). For
fixed \(C\), \eqref{eq:negative} therefore implies the Subspace
Theorem inequality for a fixed \(\eps>0\). A proper subspace occurs
infinitely often, contrary to the diagonal choice and independence
of the basis. For \(r=1\) the constant value of \(\B\) gives the
contradiction directly.

\subsection{Infinite words and descent}
For an infinite word satisfying both weak inequalities use the finite
statement with \(A+1\) and double its decay constant for the infinite
statement. Long enough prefixes then satisfy the finite inequalities
by convergence, with the required slack on both sides. A polynomial
vanishing at one contraction and nonzero at another now contradicts
\eqref{eq:separate} along any subsequence with \(P_a(n)\le Cn\).
This proves equality of the ideals. The argument applies in each
fixed finite extension.

Suppose a coordinate is algebraic, with value \(\alpha\in K_v\).
Apply the ideal assertion over \(E=K(\alpha)\subset K_v\) to
\(Z-\alpha\) at the inclusion place. Every \(K\)-embedding
\(\tau:E\to\overline{K_v}\) induces a contraction above \(v\).
At that place the same linear polynomial vanishes. The embeddings
extend continuously for the induced topology and agree on the limit
of the \(K\)-partial sums. In particular \(\tau(\alpha)=\alpha\),
even for embeddings inducing the same place. The normalized absolute
value upstairs restricts to a positive power of the one downstairs,
which does not change this argument. Separability gives \(\alpha\in K\).
The original ideal assertion gives this value at every contraction,
completing the proof of Theorem~\ref{thm:transfer}.

\section{Digits and integer orbits}\label{sec:digits}

\subsection{Greedy states}
A first consequence of Theorem~\ref{thm:transfer} is that any
finite-alphabet series at a contraction with algebraic value outside
the embedded \(K\) has superlinear complexity. This applies equally
with the first exponent 1, since this multiplies the value by \(x\).
Adding or removing a fixed prefix changes the complexity by at most
the length of that prefix.

\begin{proof}[Proof of Theorem~\ref{thm:greedy}]
Set \(K=\Q(\beta)\), \(x=1/\beta\), \(\alpha=t/x\), and suppose
\(P_a(n)\le Cn\) for arbitrarily large \(n\), with \(C\) a fixed
positive integer. Theorem~\ref{thm:transfer} gives \(\alpha\in K\)
and \(F_u(a)=\alpha\) at every \(u\in S_x\).

At such a length two equal \(n\)-blocks begin at \(i\) and \(i+j\),
with \(j>0\) and \(k=i+j\le Cn\), by counting the first \(Cn+1\)
starts. Let \(U\) be the prefix of length \(i\) and \(V\) the next
\(j\) digits. Then \(UVVV\cdots\) agrees with \(a\) through the
first \(k+n\) letters, even when the blocks overlap, by successively
subtracting \(j\) from positions in the second block. Write
\(F_i=F(U)\), \(F_k=F(UV)\), and put
\[
 R=(1-x^j)(\alpha-F_i)-x^iF(V)
                 =(\alpha-F_k)-x^j(\alpha-F_i).
\]
If \(R\ne0\), comparison with the periodic series gives
\(\log|R|_u\le-\lambda_u(k+n)+O(1)\) at each contraction.
Elsewhere \(R\) is a polynomial of degree at most \(k\) in \(x\)
with coefficients in a fixed finite set. Hence
\[
 \sum_{u\notin S_x}\log|R|_u\le k h(x)+O(\log(k+2)).
\]
At a neutral infinite place the ordinary norm grows at most linearly
in \(k+1\), and at finite places only fixed coefficient denominators
contribute beyond the powers of \(x\). Since
\(\sum_{u\in S_x}\lambda_u=h(x)>0\), the product formula forces
\(R=0\) for large \(n\).

The actual tail states are \(H_i=x^{-i}(\alpha-F_i)=T^i(t)/x\)
and similarly for \(k\). Thus \(0=R=x^k(H_k-H_i)\). Equality of
the states gives equality of their entire futures under \(T\).
This proves eventual periodicity without any assumption on the
admissibility of the periodic approximation.
\end{proof}

\subsection{Rational bases}
Let \(p>q\ge1\) be coprime and \(x=q/p\).

\begin{corollary}\label{cor:rational}
Every real expansion of an algebraic irrational in base \(p/q\)
with bounded integer digits has superlinear complexity, whether
greedy or not. If the alphabet has distinct residues modulo \(p\),
any expansion of an algebraic real number is eventually periodic
or has superlinear complexity.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:transfer} with \(K=\Q\). If the complexity
ratio has finite lower limit and the value is algebraic, all values
are the same rational \(a/b\) in the indexing starting at 0.
This proves the first assertion. For the second, write the digits
as \(d_i\) and consider
\[
       T_j=x^{-j}\left(a/b-\sum_{i<j}d_i x^i\right).
\]
The real tails are bounded. Their denominators divide \(bq^j\),
and at each prime of \(q\) the common value identifies them with
integral digit tails. Their denominators thus divide \(b\), leaving
only finitely many states.

For large \(j\), \(C_j=T_j/p\) is integral at all primes of \(p\).
Indeed \((p/q)^j a/(bp)\) is eventually integral there and each
earlier digit has multiplier \(p^{j-i-1}/q^{j-i}\). In
\(pC_j=d_j+qC_{j+1}\) the successor determines \(d_j\) modulo
the full \(p\), hence determines the digit and the predecessor.
If there are \(M\) possible states, some gap between 1 and \(M\)
occurs between equal states arbitrarily late. Pulling these equalities
back gives this period throughout a fixed final tail.
\end{proof}

For example, every \emph{purely fractional} representation
\(1=\sum_{j\ge1}d_j(2/3)^j\) by bounded integers has superlinear
complexity. The same sum at 2 belongs to \(2\Z_2\), so cannot be 1.
Admitting a units digit would allow the word \(1000\cdots\).

\begin{corollary}\label{cor:twobases}
Let \(p_1/q_1\) and \(p_2/q_2\) be multiplicatively independent
rational numbers greater than \(1\). If an irrational real number has
expansions with bounded integer digits in both bases, with complexity
functions \(P_1\) and \(P_2\), then
\(\limsup_n (P_1(n)+P_2(n))/n=\infty\).
\end{corollary}

\begin{proof}
If \(P_1(n)+P_2(n)=O(n)\), both values are transcendental by the first
assertion of Corollary~\ref{cor:rational}. They coincide up to rational
affine changes, contradicting Theorem~\ref{thm:indep} at the infinite
place.
\end{proof}

\subsection{The ceiling word}
For \(p>q>1\), an integer recurrence \(qz_{j+1}=p z_j+d_j\)
satisfies
\begin{equation}\label{eq:orbit}
       z_0+\frac1p\sum_{j<m}d_j x^j=x^m z_m .
\end{equation}
If the integer digits are bounded, the right side has a real limit
and tends to zero at every prime of \(q\). A nonzero real limit
therefore implies superlinear complexity by
Theorem~\ref{thm:transfer}, applied to the polynomial \(z_0+Z/p\).

\begin{corollary}\label{cor:ceil}
For coprime \(p>q>1\), let \(z_0,r\in\Z\) and set
\[
 z_{j+1}=\ceil{(p z_j+r)/q},\qquad e_j=qz_{j+1}-p z_j-r .
\]
The word \(e\) is constant for \(-q<(p-q)z_0+r\le0\) and has
superlinear complexity otherwise. In particular for \(r=0\),
\(p=3,q=2\), the parity word has superlinear complexity for every
positive integer seed.
\end{corollary}

\begin{proof}
Use \(d_j=r+e_j\) in \eqref{eq:orbit}. Here \(0\le e_j<q\), and
\(e_j\equiv-pz_j-r\bmod q\) bijectively recodes the residues.
If the real limit is zero, subtract the infinite series in
\eqref{eq:orbit} and divide by \(x^m\) to see that \(z_m\) is
bounded. The ceiling map is strictly increasing on the integers,
so a nonfixed seed has a strictly monotone unbounded orbit. The
displayed inequalities are exactly the fixed point condition.
\end{proof}

There is also a finite conclusion. For a fixed digit bound and
\(A>0\) there is \(L'>0\) such that for each fixed \(C\ge1\) and
all sufficiently large \(n\), an integer segment in
\eqref{eq:orbit} with
\[
 m\ge L'C^3n,\qquad h(z_0)\le ACn,\qquad
                      |x^m z_m|_\infty\ge e^{-ACn}
\]
has more than \(Cn\) distinct \(n\)-blocks of digits. Apply
\eqref{eq:separate} with \(G=Y+Z/p\) and a prime of \(q\), where
integrality gives \(|x^m z_m|_v\le e^{-\lambda_v m}\).
For the \emph{ceiling code} with fixed \(r\), length-\(n\) error
blocks correspond bijectively to starting residues modulo \(q^n\).
Congruent starts give the same error and congruent successors modulo
\(q^{n-1}\). Conversely, identical errors imply
\(q^n\mid p^n(z-z')\), hence \(q^n\mid z-z'\). The forward
implication uses the ceiling rule and need not hold for arbitrary
bounded errors.

Akiyama, Frougny and Sakarovitch \cite[Proposition 26]{AFS}
proved nonperiodicity for nonzero paths of the rational-base
representation tree. Rossi \cite[Theorem 1]{Rossi} characterizes
a particular representation by the real value and simultaneous
vanishing at the denominator primes. In \eqref{eq:orbit} the
vanishing follows from integrality. For the unshifted ceiling map
with a positive integer seed, Dubickas \cite[Theorem 3]{DubSeq}
obtained \(\liminf P(n)/n\ge\log q/\log(p/q)\).
Andrieu, Eliahou and Vivion \cite[Conjecture 1.2]{AEV} conjecture
normality for maximal words and for minimal words with nonempty
seed, each over its respective alphabet.

At \(3/2\), put \(K_0=\lim_m(2/3)^m z_m\) for \(z_0\ge1\).
Stephan \cite[Proposition 6.1 and Theorem C]{SteMin} gives the
\(2\)-adic identity and proves that \(\limsup P(n)/n=\infty\)
or \(K_0\) is irrational. For rational \(K_0\) we can infer the
full limit from his proof of Theorem 5.9. For fixed \(C\), each
\(n\) with \(P(n)\le Cn\) gives a second repetition index \(c\)
bounded by his Theorem 5.6, while \(n\le c+z_0\) by his
Theorem 4.7. Corollary~\ref{cor:ceil} leaves the arithmetic
nature of \(K_0\) unrestricted. The signed steering word in
\cite{SteNear,SteRate} uses nearest integers to the powers themselves.

\section{Several arguments at a common place}\label{sec:series}

We begin the proof of Theorem~\ref{thm:indep} with a statement
requiring only a common sequence of lengths. For a transcendental
\(\alpha\in K_v\) consider the following exceptional approximation
condition. There are nonzero \(P_j\in K[X]\) of bounded degree with
\begin{equation}\label{eq:exception}
 \begin{gathered}
 0\ne P_j(\alpha),\qquad N_j=-\log|P_j(\alpha)|_v\longrightarrow\infty,\\
              \ha(\operatorname{coeff} P_j)=o(N_j).
 \end{gathered}
\end{equation}
For real \(\alpha\) and \(K=\Q\) this is the \(U\)-number condition,
by clearing denominators in bounded degree. For an irrational with
linear complexity in an ordinary integer base, the results of
Adamczewski and Bugeaud \cite[Theorem 1.1 and Corollary 2.2]{AB3}
leave only the Liouville case of this exception. For special lacunary
series see Bilu, Marques and Moreira \cite{BMM}.

\begin{proposition}\label{prop:sparse}
Under the hypotheses of Theorem~\ref{thm:indep}, replace the global
complexity bounds by \(P_{a^{(i)}}(n)\le Cn\) for every \(i\)
along one sequence \(n\to\infty\), with \(C\) fixed. In every
minimally algebraically dependent subfamily each value satisfies
\eqref{eq:exception}. In particular, for two values independence
holds if either fails \eqref{eq:exception}.
\end{proposition}

We do not resolve the case of sparse common lengths alone when both
values satisfy \eqref{eq:exception}. The proof in the next section
will use linear bounds at lengths determined by the errors themselves.

\subsection{A field of sequences}
For now let \(n\to\infty\) be any sequence of positive integers.
Fix a nonprincipal ultrafilter \(\U\) on its index set \(\Z_{>0}\).
A set is called large if it belongs to \(\U\). Bounds on sequences
are understood on a large set. Put
\[
 \ell_u(z)=\lim_{\U} n^{-1}\log|z|_u,\qquad \nu(z)=-\ell_v(z).
\]
For local sequences we use only \(u=v\). Take the ring of sequences
in \(K_v\) with \(|z|_v\le e^{O(n)}\) modulo the ideal with
\(\nu=+\infty\). The quotient \(\Omega\) is a field. Indeed a
surviving sequence satisfies \(|z|_v\ge e^{-O(n)}\) on a large set,
where we take its inverse. The triangle inequality gives a well-defined
valuation \(\nu\) on the quotient, even at an infinite place, since
the log of any fixed factor divided by \(n\) tends to zero.
Constant sequences embed \(K_v\) in \(\Omega\).

Let \(L\) consist of sequences in \(K\) with \(h(z)=O(n)\), modulo
equality on a large set. The height inequalities make \(L\) a field.
The product formula shows that \(L\) embeds in \(\Omega\) and
\(\ell_u\) is finite on \(L^\times\) for every \(u\). Write
\(\bar h(z)=\lim_{\U}h(z)/n\) on \(L\).

For each \(x_i\) take a copy \(\Gamma_i\) of the additive group of
integer sequences of size \(O(n)\), modulo equality on a large set
and then modulo constant integers. Put \(\Gamma=\bigoplus_i\Gamma_i\).
It is torsion free, since a sequence with a fixed nonzero multiple
constant on a large set is itself constant there. A degree \(g\)
has a representative
\[
 u_g=\prod_i x_i^{a_i}\in L^\times,\qquad
 w(g)=\nu(u_g),\qquad \llog(g)=(\ell_u(u_g))_{u\in\Sigma},
\]
where \(\Sigma\) contains all infinite places and all nonunit places
of the \(x_i\). Thus \(u_g\) consists of \(\Sigma\)-units and is
defined up to a factor in \(K^\times\). Both \(w,\llog\) are additive,
\(w(g)=-\llog(g)_v\), and \(\sum_u\llog(g)_u=0\). Distinct degrees
have nonconstant ratio by multiplicative independence, comparing
two indices in any putative large set of constancy. The weights
can coincide.

\begin{lemma}\label{lem:units}
The \(u_g\) of distinct degrees are linearly independent over \(K\).
\end{lemma}

\begin{proof}
Take a shortest dependence with \(l\) terms. The ratio test gives
\(l\ge3\). Express the \(l\) monomials as fixed linear forms in the
first \(l-1\). Any \(l-1\) of the forms are independent. At each
\(u\in\Sigma\) omit one of largest absolute value, fixing the
choices on a large set. Since all monomials are units outside
\(\Sigma\), \eqref{eq:budget} for the first \(l-1\) monomials
equals the negative projective log height of the full tuple.
This height dominates that of the input and tends to infinity along
\(\U\). Otherwise a nonconstant ratio would have bounded height on
a large set, hence be constant on a large subset by Northcott's
theorem. The Subspace Theorem gives a shorter fixed relation, since
one of finitely many covering subspaces contains the input on a
large set.
\end{proof}

Let \(R_0\) be the ring of finite \(K\)-sums of the \(u_g\) and
\(R=\Frac R_0\). Every finitely generated subgroup of \(\Gamma\)
is free abelian. By choosing lifts of a basis and using their
products we identify its ring with a Laurent polynomial ring, by
Lemma~\ref{lem:units}. With arbitrary lifts we retain the constant
factors \(u_g u_h/u_{g+h}\in K^\times\) in multiplication.

We shall repeatedly use the following consequence of
\eqref{eq:budget}. For a tuple \(Z\) of \(K\)-linearly independent
elements of \(L\) and any fixed local frames as there,
\begin{equation}\label{eq:limitbudget}
                         \lim_{\U}\B(Z)/n\ge0 .
\end{equation}
Indeed \(\hpr(Z)=O(n)\), so a strictly negative limit would give a
fixed Subspace Theorem inequality on a large set. A fixed relation
would then hold in \(L\). Dimension one follows directly.

\subsection{A bound independent of the support}
\begin{lemma}\label{lem:weight}
Let \(E_1,\ldots,E_s\in L\) be linearly independent over \(R\)
with \(\bar h(E_i)\le H\). For a nonempty finite sum
\(q=\sum_{i,g}c_{ig}E_i u_g\), \(c_{ig}\in K\), collect equal
terms and put \(a=\min_{c_{ig}\ne0}w(g)\). Then
\begin{equation}\label{eq:weight}
              a-H\le\nu(q)\le a+(1+s(s+1))H .
\end{equation}
\end{lemma}

\begin{proof}
The lower bound follows from \(|\ell_v(E_i)|\le H\). Choose a
minimizing index \(i_0\), and in this index the least minimizing
degree \(g_0\) for a translation-invariant order on the group
generated by the support. Identify this group with \(\Z^f\).
Let \(B_t=[-t,t]^f\cap\Z^f\). For a fixed \(c\) all translates of
\(B_t\) by support degrees lie in \(B_{t+c}\). In rank zero both
boxes are singletons.

The coordinates \(E_i u_h\), \(h\in B_{t+c}\), are \(K\)-linearly
independent by the hypotheses and Lemma~\ref{lem:units}. At \(v\)
replace those indexed by \((i_0,h+g_0)\), \(h\in B_t\), by
\(u_h q\). Order the lattice by weight and then by the chosen order.
The replacement minor is triangular with nonzero diagonal, since
every other term of index \(i_0\) moves strictly forward. Use the
coordinate forms elsewhere.

Before replacement the limit of \(\B/n\) is at most
\(s|B_{t+c}|(s+1)H\), as in \eqref{eq:negative}. Each replacement
changes it by
\[
 -w(h)-\nu(q)-\ell_v(E_{i_0})+w(h+g_0)\le -\nu(q)+a+H .
\]
Apply \eqref{eq:limitbudget} for this fixed box, divide by \(|B_t|\),
and only then let \(t\to\infty\). The ratio of box sizes tends to 1,
giving \eqref{eq:weight}.
\end{proof}

\subsection{Formal series}
Use formal sums \(\sum_g c_g u_g\), \(c_g\in K\), whose support
is bounded below in weight and finite below each real weight bound.
Products are well defined, since every truncation of a product
involves only finitely many terms of each factor. Use representatives
on the separate \(\Gamma_i\) and products of them on \(\Gamma\).

These series embed in \(\Omega\). In fact \eqref{eq:weight} for
\(E_1=1\), \(H=0\), gives every nonzero finite sum exactly its
least weight, including when that weight is attained several times.
The truncations \(q_j\) to weights \(<j\) therefore satisfy
\(\nu(q_j-q_k)\ge\min(j,k)\). To realize a limit, choose at stage
\(l\) a large set on which the index is at least \(l\), the first
truncation is bounded by a fixed exponential, and
\[
 n^{-1}\log|q_j-q_k|_v\le-\min(j,k)+1/l\qquad(1\le j,k\le l)
\]
for the chosen representatives. Intersect these sets successively.
At each index take the truncation of the largest retained stage,
using zero off the first set. Comparison with the first truncation
gives an exponential bound. The retained stage tends to infinity
along \(\U\), so comparison with any fixed \(j\) gives the desired
limit to weight at least \(j\). The limit is unique in \(\Omega\).
The lower bounds on weights show that addition and multiplication
commute with these limits. A nonzero series has its least weight.

Moreover \eqref{eq:weight} remains true for \(q=\sum_i E_i f_i\)
with such formal series \(f_i\), not all zero. For a large fixed
cutoff \(T\) the least weight \(a\) in the coefficients is unchanged.
The omitted part has valuation at least \(T-H\), whereas the retained
part has valuation at most \(a+(1+s(s+1))H\). This proves the
assertion, including nonvanishing.

Let \(H_i\) denote the fraction field of the series ring on
\(\Gamma_i\), and \(R_i\) the corresponding field of fractions of
finite sums. The multiplication map
\[
                     H_1\otimes_K\cdots\otimes_K H_l\longrightarrow\Omega
\]
is injective. Clear denominators in each factor. The groups use
disjoint coordinates, so the joint coefficients are tensor products
of coefficient functionals. On the span of any finite list of series,
these functionals span the dual, since their common kernel is zero.
Taking their products detects every nonzero tensor. Write \(H_*\)
for the fraction field of the image. It contains \(R\), the fraction
field generated by the \(R_i\). Also \(H_*\) and \(L\) are linearly
disjoint over \(R\). Indeed, a relation over \(H_*\) on \(R\)-independent
\(E_i\in L\) would clear to one with joint series coefficients,
contradicting the extended \eqref{eq:weight}.

\subsection{Representing a digit series}
Suppose \(P_{a^{(i)}}(m)\le Cm\) with \(m=\floor{\delta n}\)
for a fixed \(0<\delta\le1\). Apply Lemma~\ref{lem:compress} to
prefixes of length \(n^2\). We obtain in \(\Omega\)
\begin{equation}\label{eq:represent}
           \alpha_i=\sum_j A_{ij} f_{ij},\qquad
     A_{ij}\in L,\quad \bar h(A_{ij})\ll_C\delta ,
\end{equation}
where the \(f_{ij}\) are series on \(\Gamma_i\) with nonnegative
starts. The number of coefficients is bounded independently of
\(\delta\).

Here are details of the passage to series. Pad the lists of
coefficients to a common length. Order the terms by start with a
fixed rule for ties, padding absent starts by infinity. For each
fixed position in the list of terms, take the limit of its start
divided by \(n\) along \(\U\). When finite, the start gives a degree
and the label is fixed on a large set. Only boundedly many positions
can have limit below a fixed bound, by the local count in
Lemma~\ref{lem:compress}. Collect degrees which agree modulo constant
shifts, retaining the corresponding constants in \(K\). At any
fixed threshold \(T\), terms at its boundary have size
\(e^{-Tn+o(n)}\) in the local absolute value, and the more distant
terms are bounded by summing successive windows. The omitted digit
tail beyond \(n^2\) is negligible. Thus the series give
\eqref{eq:represent} to every fixed precision. Only finitely many
choices of labels are required at each precision.

\begin{proof}[Proof of Proposition~\ref{prop:sparse}]
Use the common lengths as scales \(n\), with \(\delta=1\).
Choose a transcendence basis \(\mathcal T_i\) of \(H_i/R_i\).
Their union is algebraically independent over \(R\). Indeed, the
monomials in \(\mathcal T_i\) are linearly independent over \(R_i\)
inside \(H_i\), and a tensor product over \(K\) of injective
\(K\)-linear maps is injective. Hence the monomials in
\(\bigcup_i\mathcal T_i\) are linearly independent over
\(R_1\otimes_K\cdots\otimes_K R_l\) inside
\(H_1\otimes_K\cdots\otimes_K H_l\), and, after clearing denominators,
over \(R\) inside \(\Omega\) by the injectivity of the multiplication
map. By linear disjointness the union remains independent over \(L\).

By \eqref{eq:represent} each \(\alpha_i\) is algebraic over
\(L(\mathcal T_i)\). In a minimally dependent family it is also
algebraic over the field generated over \(K\) by the other values,
hence over \(L(\bigcup_{j\ne i}\mathcal T_j)\). These two assertions
force \(\alpha_i\) to be algebraic over \(L\). To see this, choose
finite sets \(\mathcal S_1,\mathcal S_2\) of basis elements on the two
sides witnessing algebraicity. If \(\alpha_i\) were transcendental over
\(L\), then over \(L(\alpha_i)\) the sets would have transcendence
degrees \(|\mathcal S_1|-1,|\mathcal S_2|-1\). Their union would have
degree at most \(|\mathcal S_1|+|\mathcal S_2|-2\) there, but
independence gives \(|\mathcal S_1|+|\mathcal S_2|-1\).

A nonzero annihilator over \(L\) gives, on a large set, nonzero
\(K\)-polynomials of bounded degree and affine coefficient height
\(O(n)\). Their values at the constant \(\alpha_i\) are nonzero by
transcendence over \(K\), yet zero as a class in \(\Omega\).
Taking an ordinary subsequence on which the negative log absolute
value divided by \(n\) tends to infinity proves \eqref{eq:exception}.
\end{proof}

\section{Changing the scale}\label{sec:change}

The exceptional approximations in \eqref{eq:exception} suggest
measuring the series at the scale \(n=\floor{N_j}\). At a small
fixed fraction of this scale the coefficients in \eqref{eq:represent}
have small normalized height. They may have relations over \(R\).
We need to eliminate those relations without moving the exponent
vectors far in any direction.

\subsection{A bound for Laurent polynomial relations}
Use the maximum norm on \(\R^\Sigma\).

\begin{lemma}\label{lem:change}
Let \(A_1,\ldots,A_s\in L\) have \(\bar h(A_i)\le H\), and choose
an \(R\)-basis \(E_1,\ldots,E_r\) of their span from this list.
There exist \(0\ne D\in R_0\) and \(P_{ij}\in R_0\) with
\begin{equation}\label{eq:change}
 D A_i=\sum_j P_{ij} E_j,\qquad
 \norm{\llog(g)}_\infty\le s(s^2+|\Sigma|)H
\end{equation}
for every degree \(g\) occurring in \(D\) or any \(P_{ij}\).
\end{lemma}

\begin{proof}
Omit zero entries. Each nonbasis member and the basis elements with
nonzero coefficients in its expression form a minimally dependent
list. Take one such list, relabelled \(A_1,\ldots,A_l\). Clear
denominators in its relation, and in a finite rank lattice containing
the support use multiplicative lifts. Divide by the greatest common
divisor in the Laurent polynomial ring over \(K\) to obtain
\[
                    \sum_{i=1}^l P_i A_i=0 .
\]
All Laurent polynomial relations in this lattice are multiples of
the row \(P\) in the same ring. In fact minimality gives uniqueness
up to a scalar in \(R\). Taking the ratio of corresponding entries
puts that scalar in the smaller fraction field. Its denominator in
lowest terms divides all the \(P_i\), so is a unit.

Write \(S=\bigcup_i\supp P_i\), let \(B_t\) be the lattice box used
in Lemma~\ref{lem:weight}, and put
\[
                 I_t=\{h:h+S\subseteq B_t\}.
\]
The \(K\)-relations among \(A_i u_g\), \(1\le i\le l,\ g\in B_t\),
have as a basis the translates \(u_h P\) for \(h\in I_t\).
Indeed, in any one coordinate direction the largest exponents of
two nonzero Laurent polynomials add under multiplication, as do
the smallest. This follows by treating the other variables as
coefficients in a domain. Thus if a multiple \(QP\) fits in the box,
every degree of \(Q\) lies in \(I_t\), even if interior terms cancel.
Conversely every indicated translate fits. They are independent
since multiplication by a nonzero row is injective.

At \(u\in\Sigma\) choose a term \((i_u,g_u)\) of \(P\) maximizing
\(\llog(g)_u\), breaking ties by a translation-invariant order on
degrees and then by index. Delete the coordinates
\((i_u,h+g_u)\) for \(h\in I_t\). The corresponding minor of the
translated rows is triangular with the chosen coefficient on the
diagonal, since every other term in the same index gives a strictly
lower column. The remaining
\(r_t=l|B_t|-|I_t|\) coordinates are a \(K\)-basis of the span.
Use one of these bases as the input point, and express each local
basis as forms on it. For fixed \(t\) these are fixed invertible
changes over \(K\).

Before deletion the sum over \(\Sigma\) in normalized logarithms
is at most \(l|B_t|H\). Each translating monomial contributes zero
in total. Thus the deleted sum is at least
\[
 |I_t|\left(\sum_{u\in\Sigma}\max_{g\in S}\llog(g)_u-|\Sigma|H\right).
\]
The outside term for the input basis is at most \(r_t lH\), since
all monomials are units there. Apply \eqref{eq:limitbudget}, divide
by \(|I_t|\) for large \(t\), and let \(t\to\infty\). As
\(|B_t|/|I_t|\to1\), this gives
\[
          \sum_{u\in\Sigma}\max_{g\in S}\llog(g)_u
                                  \le (l^2+|\Sigma|)H .
\]
Translate the support by the negative of any one of its degrees.
The left side is unchanged, and all its summands are now nonnegative.
It bounds the sum of the positive coordinates of each translated
vector, hence also the absolute values of its negative coordinates
by the zero sum formula. This bounds each numerator and denominator
in the expression for the nonbasis member. Multiplying the at most
\(s\) resulting denominators gives \eqref{eq:change}, since vectors
add under multiplication. For a list consisting only of basis
members and zeros take \(D=1\).
\end{proof}

\subsection{Separating one direction}
\begin{proof}[Proof of Theorem~\ref{thm:indep}]
Suppose there is a minimally dependent subfamily, indexed again by
\(1,\ldots,l\), \(l\ge2\). Take a nonzero irreducible relation
\(f(\alpha_1,\ldots,\alpha_l)=0\) over \(K\). It involves every
variable and every proper subfamily is algebraically independent.
By Proposition~\ref{prop:sparse}, \(\alpha_1\) satisfies
\eqref{eq:exception}. Now use \(n=\floor{N_j}\) as the sequence
of scales in Section~\ref{sec:series}. All fields and limits in
this proof refer to these new scales.

Abbreviate \(P=P_j\) and \(U=P(\alpha_1)\). Thus \(\nu(U)=1\),
and the coefficient heights are \(o(n)\). We can fix \(\deg P\)
on a large set, and it is positive by the product formula.
With \(\mathbf X'=(X_2,\ldots,X_l)\), write
\[
 \Res_{X_1}\bigl(f(X_1,\mathbf X'),S-P(X_1)\bigr)
                  =\sum_{i=0}^b Q_i(\mathbf X') S^i,\qquad
                    b=\deg_{X_1} f .
\]
The degrees are bounded and the coefficient heights are \(o(n)\)
by the determinant formula. The coefficient \(Q_b\) is the leading
\(X_1\)-coefficient of \(f\) raised to \(\deg P\), by the product
formula for resultants over \(K(\mathbf X')\). In particular
\(V_b=Q_b(\alpha_2,\ldots,\alpha_l)\) is a fixed nonzero element
of \(K_v\). Putting \(V_i=Q_i(\alpha_2,\ldots,\alpha_l)\) gives
\begin{equation}\label{eq:res}
             \sum_{i=0}^b V_i U^i=0,\qquad
        \nu(V_i)\ge0,\qquad \nu(V_b)=0 .
\end{equation}
We omit the zero classes in \(\Omega\), which may include sequences
of nonzero values. Fix the smallest remaining index \(i_0\) and
write \(a_i=\nu(V_i)<\infty\) for all retained indices.

Define vectors
\[
 \mathbf v_i=\frac{(\log |x_i|_u)_{u\in\Sigma}}{-\log |x_i|_v}.
\]
Their \(v\)-coordinates are \(-1\), and they are linearly independent
over \(\R\). Indeed a real relation on the unnormalized vectors
would, by rounding large multiples of its coefficients, give
unbounded integer tuples with uniformly bounded log vectors.
Multiplicative independence gives infinitely many distinct elements
of \(K\) of bounded height, contradicting Northcott's theorem.
Fix a real linear functional \(\pi\) equal to 1 on \(\mathbf v_1\)
and zero on the other \(\mathbf v_i\).

Choose a small fixed \(0<\delta<1\). We detail the uniformity in
\(\delta\) of two applications of Lemma~\ref{lem:change}.

\smallskip
\noindent\emph{First change of basis.}
Apply \eqref{eq:represent} at \(m=\floor{\delta n}\), with the
same \(C\) for every \(\delta\) by the global bound. Expand \(U\)
and all \(V_i\) using these representations. The scalar coefficients
are products of boundedly many \(A_{ij}\) times coefficients of
\(P,Q_i\). The number of different products is bounded in terms of
\(C\), the fixed data and the degree bounds alone. Each has normalized
height \(O(\delta)\). Their series can have arbitrarily many terms
below a given weight as \(\delta\) decreases.

Use Lemma~\ref{lem:change} on the union of these lists, with one
denominator \(D\) and one basis \(E\). Every degree introduced by
the change has vector \(O(\delta)\), and \(\nu(D)=O(\delta)\)
by Lemma~\ref{lem:weight} with basis 1. Combine like degrees in
each basis coefficient separately. By the series version of
\eqref{eq:weight}, the minimum weights in \(DU\) and \(DV_i\)
are \(1+O(\delta)\) and \(a_i+O(\delta)\), respectively.

Each surviving degree of \(DU\) has vector
\(t\mathbf v_1+O(\delta)\), \(t\ge0\), since the starts before
reduction are on the first ray. Thus for every such degree \(g\)
\[
        w(g)\ge1-O(\delta),\qquad
                   \pi(\llog(g))=w(g)+O(\delta).
\]
For each degree \(g\) of \(DV_i\) the original vector is in the
span of the other rays, so
\[
        w(g)\ge a_i-O(\delta),\qquad \pi(\llog(g))=O(\delta).
\]
In these statements the vectors are attached to monomials. We do
not evaluate any completed local series at an additional place.

\smallskip
\noindent\emph{Second change of basis.}
Use the list of monomials of degree at most \(b+1\) in the members
of \(E\), including 1. Its size is again bounded independently of
\(\delta\) and its normalized heights are \(O(\delta)\).
Lemma~\ref{lem:change} supplies a common denominator \(D'\), a
basis \(E'\) and shifts of size \(O(\delta)\). Multiply
\eqref{eq:res} by \(D'D^{b+1}\). The summand of index \(i\) is now
\[
                  D'D^{b-i}(DV_i)(DU)^i .
\]
It has valuation \(a_i+i+O(\delta)\), so the least weight in its
reduced \(E'\)-expansion is \(a_i+i+O(\delta)\) by
\eqref{eq:weight}. Every surviving degree \(g\) comes from at
least one product in which the \(i\) factors from \(DU\) contribute
some total weight \(t\). The first change and the bounded shifts of
the second give
\begin{equation}\label{eq:project}
 t\ge i-O(\delta),\qquad w(g)\ge t+a_i-O(\delta),\qquad
                       \pi(\llog(g))=t+O(\delta).
\end{equation}
A reduction of mixed products alone would give no separate bound
on the contribution from \(DV_i\). All constants here are uniform
because \eqref{eq:weight} and \eqref{eq:change} depend on list size
and height, independently of the number of terms in the series.

Take a nonzero term at the least weight of the reduced summand of
index \(i_0\). By \eqref{eq:project} its projection is
\(i_0+O(\delta)\). Every term from a larger index has projection at
least \(i_0+1-O(\delta)\). For sufficiently small fixed \(\delta\)
the chosen term therefore survives in its basis coefficient in the
sum. The extended \eqref{eq:weight} excludes vanishing against
\(E'\), contradicting \eqref{eq:res}.
\end{proof}

\begin{remark}
The use of all large lengths occurs when \(m=\floor{\delta n}\)
is chosen after measuring the errors in \eqref{eq:exception}.
Common good lengths with bounded ratios of successive lengths
would suffice, since \(P_a\) for an infinite word is nondecreasing.
For three or more arguments, pairwise multiplicative independence
does not by itself give the functional \(\pi\) used above.
\end{remark}

\section{Counting candidates for Mahler's problem}\label{sec:mahler}

\subsection{The earlier exponents}
Mahler \cite[pp.~320--321]{Mahler} concluded with the bound
\(X^{0.7}\) for large \(X\). The Fibonacci exponent
\(\log_2\varphi\), \(\varphi=(1+\sqrt5)/2\), often quoted for
his argument, follows by counting all binary words avoiding \(11\).
Flatto \cite{Flatto} obtained \(\kappa=\log_2(3/2)\), as recorded
by Flatto, Lagarias and Pollington \cite[pp.~126--127]{FLP} and
Bugeaud \cite[\S3.2]{BugBook}. In \cite[Theorem 1.1]{FLP}, taking
\(s=0,t=1/2,p=3,q=2\) gives exactly
\(\min(\log_2(3/2),\log_2\ceil{3/2})=\kappa\).

The forbidden residues studied by Dubickas and Mossinghoff \cite{DM}
give lower bounds for the first possible \(Z\)-number. Results on
confinement at width \(1/p\) for powers of \(p/q\) include Bugeaud
\cite{Bug}, Dubickas \cite{DubWidth} and the recent paper of
De Jes\'us \cite{DJ}. At \(3/2\) this width is \(1/3\), strictly
smaller than the half interval here.

Coon \cite[\S\S28 and 31]{Coon} studies the same finite tree,
including renewal of the cylinder counts (SB.141), individual
Fourier modes and divisibility along runs of small phases (SB.143).
SB.153 gives the passage to real \(Z\)-numbers at Flatto's exponent.
The stronger estimate in SB.144 is conditional on a counting
decomposition at depth \(8k\) for intervals of size \(2^{7k}\)
and an error \(E\) satisfying \(5^{8k}E\le C_0 7^{8k}\).
We use a different depth and sum over frequencies. A precedent
for the centered Fej\'er estimate is \cite[Theorem 3 and \S6]{RS279},
for languages of Collatz parity words.

\subsection{Integer parts and real cylinders}
Write \(\xi\gamma^j=z_j+r_j\) with integer part \(z_j\) and
\(0\le r_j<1/2\). For even \(z_j\) the next integer part is
\(3z_j/2\). For odd \(z_j\) staying below \(1/2\) forces a carry.
Consequently
\[
 z_{j+1}=\ceil{3z_j/2},\qquad
 3r_j=d_j+2r_{j+1},\qquad d_j=z_j\bmod2 .
\]
The zero seed cannot track a growing positive real. The seed
determines \(r_0=\frac13\sum_{j\ge0}d_j(2/3)^j\), so determines at
most one \(\xi\). The numbers \(y_j=2r_j\) satisfy
\(y_{j+1}=\gamma y_j-d_j\in[0,1)\). Thus \(d_j\) are the greedy
digits of \(y_0\) and the first \(N\) form a word in \(\W_N\).

For this ceiling code the seed residue associated to any binary
word of length \(N\) is
\begin{equation}\label{eq:residue}
 R_N(d)\equiv-\sum_{j=0}^{N-1}d_j 2^j3^{-j-1}\pmod {2^N},
\end{equation}
by \eqref{eq:orbit}, with inverses taken modulo \(2^N\).
This is a bijection on the full binary language, since the first
different bit determines the exact 2-order of a difference.
Let \(B_N=R_N(\W_N)\), with representatives in \([0,2^N)\), and
\(A_N=|\W_N|=|B_N|\). Two consecutive ones would force a tail
\(r_j\ge5/9\). Counting the \(F_{N+2}\) words without \(11\),
where \(F_1=F_2=1\), at \(N=\ceil{\log_2 X}\) gives the Fibonacci
exponent. The word \(10101\) avoids \(11\) but already forces
\(r_j\ge133/243>1/2\).

A cylinder of greedy prefixes of length \(n\) has image under
\(T^n\) of the form \([0,b)\). Under one further step this gives
\([0,\gamma b)\) if \(\gamma b\le1\), and images \([0,1)\) and
\([0,\gamma b-1)\) otherwise. The sum of the lengths of the images,
counted with multiplicity, is \(\gamma^n\). The number of splits
is at most \(\gamma^{n+1}\), so summing from \(A_0=1\) gives
\begin{equation}\label{eq:language}
                  \gamma^n\le A_n\le3\gamma^n-2 .
\end{equation}

Call 0 and the positions just after a return to the full image
\([0,1)\) boundaries. Starting at a boundary, there is just one
continuation of any prescribed length without a return. It follows
the fractional expansion of 1. This expansion does not terminate,
since clearing denominators in a terminating expansion gives an
odd integer equal to an even one. There is at most one block of
each length making a first return. Hence each word parses uniquely
into first returns and a possibly empty incomplete last block.
The initial digits of 1 are \(101\), so \(0\) and \(100\) are
first returns. In particular either \(000\) or \(100\) can be
inserted at a boundary and leaves a boundary three steps later.

\subsection{Switches under a weighted distribution}
Put \(e(t)=\exp(2\pi\mathrm i t)\) and
\[
                  \rho=1-\gamma^{-35}/36,\qquad
                  \sigma=\rho^{1/80}.
\]

\begin{lemma}\label{lem:switch}
For \(-1/2\le\theta_i<1/2\), \(0\le i<N\), let \(K_*\) count the
indices with \(|\theta_i|\ge1/5\). Then
\begin{equation}\label{eq:cancel}
 \left|\frac1{A_N}\sum_{d\in\W_N} e\left(\sum_{i=0}^{N-1}
                      d_i\theta_i\right)\right|
                 \le \rho^{(K_*-2)/40}.
\end{equation}
\end{lemma}

\begin{proof}
Discard the last two positions and select a residue class modulo
40 containing the largest number of the remaining marked positions.
Use just those marked positions in the class. Say a selected \(i\)
is good if it is a boundary and its next three digits, starting at
\(i\), are \(000\) or \(100\). Switching these words preserves the
parse outside them and the status of every selected position.
The switches commute. On each orbit of switches, averaging over a
good position gives a factor of modulus
\[
                |\cos(\pi\theta_i)|\le(1+\sqrt5)/4<5/6 .
\]
It suffices to bound \(\E r^G\) for a uniform word, where \(r=5/6\)
and \(G\) counts good positions.

Process the selected positions in increasing order. At \(i\),
weight each word by \(r\) for every earlier good position and
normalize to a probability. We show that the probability of
being good at \(i\) under this distribution is at least
\(\gamma^{-35}/6\).

First consider a fixed prefix ending at a boundary \(j=i-t\ge0\).
Under uniform counting the conditional probability of no further
boundary through \(i\) is at most
\[
 \frac{1+\sum_{l=t+1}^{N-j} A_{N-j-l}}{A_{N-j}}
                       \le 7\gamma^{-t}
\]
by the first-return description and \eqref{eq:language}. At most
\(2+t/40\) earlier weight factors can depend on the suffix, since
their starts must be between \(j-2\) and \(i-1\). Hence under the
weighted law this upper bound increases by at most
\(r^{-2-t/40}\). Summing over prefixes costs at most the probability
of a boundary at \(j\), which is at most one. Since
\(\gamma^{-1}r^{-1/40}\le4/5\) and \(7r^{-2}<14\), the probability
that the last boundary through \(i\) lies more than 32 places back
is at most
\[
                    14\sum_{t\ge32}(4/5)^t
                    =70(4/5)^{32}<1/2 .
\]

On the complementary event stop at the \emph{first} boundary from
\(\max(0,i-32)\) through \(i\). This choice is determined by the
prefix up to that boundary. Every earlier weight is already
determined there because the selected positions are 40 apart.
Thus the suffix from the boundary is uniform. Forcing zeros from
there through \(i+2\) prescribes at most 35 letters and leaves a
full image. By \eqref{eq:language} this has probability at least
\(\gamma^{-35}/3\), and makes \(i\) good. This proves the claimed
weighted lower bound.

Each successive weight therefore multiplies the total mass by at
most \(1-(1-r)\gamma^{-35}/6=\rho\). There are at least
\((K_*-2)/40\) selected positions. Multiplication gives
\eqref{eq:cancel}.
\end{proof}

\subsection{Separation of frequencies}
Fix an integer \(J\ge1\), and for an integer \(m\ge1\) put
\(N=2Jm,\ H=2^m\). For \(0\le h<H\) integral let \(\theta_j(h)\)
be the representative in \([-1/2,1/2)\) of
\[
 \frac{h(3^{j+1})^{-1}}{2^{N-j}}\pmod 1
      \quad(0\le j<N),
 \qquad \theta_{-1}(h)=\frac h{2^{N+1}},
\]
where the inverse is modulo \(2^{N-j}\). The jumps
\[
             b_j(h)=2\theta_{j-1}(h)-3\theta_j(h)
                      \in\{-2,-1,0,1,2\}
\]
are integral by the compatibility of the inverses. Let \(k(h)\)
count nonzero jumps. Each requires a neighboring phase of magnitude
at least \(1/5\), and each phase accounts for at most two jumps.
The initial phase has magnitude less than \(1/5\) for large \(m\).
By \eqref{eq:residue} and Lemma~\ref{lem:switch}, taking a complex
conjugate if necessary,
\begin{equation}\label{eq:fourier}
 \left|\frac1{A_N}\sum_{z\in B_N}e(hz/2^N)\right|
                          \le\rho^{-1/20}\sigma^{k(h)} .
\end{equation}

\begin{lemma}\label{lem:window}
For every fixed \(J\) there is \(m_0(J)\) such that for every
\(m\ge m_0(J)\) and every \(0\le a\le N-2m\), the map
\[
      h\longmapsto (b_a(h),\ldots,b_{a+2m-1}(h)),\qquad 0\le h<H,
\]
is injective on integers.
\end{lemma}

\begin{proof}
Suppose two frequencies with difference \(0<|d|<2^m\) have
identical jumps on this interval. Put \(D=N-a+1\). The difference
of their phases at \(a-1\) is
\[
               \frac{d+M2^D}{3^a2^D},\qquad |M|\le3^a+1
\]
for an integer \(M\), by the congruence and the size of the centered
representatives. At \(a=0\) take \(M=0\). At each of the next
\(2m\) steps the difference is multiplied by \(2/3\) exactly. The
final difference is dyadic, so
\begin{equation}\label{eq:collision}
                     3^{a+2m}\mid d+M2^D .
\end{equation}
This excludes \(M=0\). Set \((X_1,X_2)=(d,M2^D)\). Use coordinate
forms at infinity and 2, and \(X_1,X_1+X_2\) at 3. The product of
their absolute values is at most
\[
               2^m(3^a+1)3^{-a-2m}\le2(2/9)^m .
\]
Indeed the factor \(2^D\) at infinity is paid for at 2 and
\eqref{eq:collision} applies at 3. The outside term in
\eqref{eq:budget} is nonpositive by integrality. The projective
log height is \(O_J(m)\), uniformly in \(a\). The Subspace Theorem
therefore puts all such points for large \(m\) on finitely many
fixed rational lines. But \(D\ge2m+1\), whence
\[
                   0<|X_1/X_2|\le2^{-m-1}.
\]
This eventually excludes every one of the lines, uniformly even
when \(a\) varies with \(m\).
\end{proof}

\begin{remark}\label{rem:collision}
The order of quantifiers is necessary. Set \(J=3^{2m}\) and
\(N=2mJ\). Euler's theorem gives \(2^N\equiv1\bmod 3^{2m+1}\).
For \(h=1\) the first phase is
\(\theta_0=(1-2^N)/(3\cdot2^N)\). Through \(j=2m\) the centered
phases are \((2/3)^j\theta_0\), since \(3^{j+1}\mid1-2^N\)
and these values have magnitude less than \(1/2\). Thus \(b_0=1\)
and \(b_1,\ldots,b_{2m}\) are all zero, just as for \(h=0\) on
that full interval.
\end{remark}

\subsection{Summing the Fourier estimates}
\begin{proof}[Proof of Theorem~\ref{thm:mahler}]
Choose once and for all
\[
                J=80\ceil{\frac{128}{1-\rho}}=536780245200 .
\]
Then \(4\sigma^J\le4/129<1/32\), by
\((1-u)^a\le(1+au)^{-1}\) for \(0<u<1\) and \(a\ge1\).
Only now take \(m\ge m_0(J)\), large enough also for
\eqref{eq:fourier}. Partition the jumps into \(J\) disjoint windows
of length \(2m\), with \(k_l(h)\) nonzero entries in window \(l\).
H\"older's inequality and Lemma~\ref{lem:window} give
\begin{equation}\label{eq:holder}
 \sum_{0\le h<H}\sigma^{k(h)}
  \le\prod_{l=1}^J\left(\sum_{0\le h<H}\sigma^{Jk_l(h)}\right)^{1/J}
  \le(1+4\sigma^J)^{2m}.
\end{equation}
For each window the sum is bounded by summing over all strings with
one zero and four nonzero choices per site.

On a circular interval of length \(1/H\) centered at \(c\), the
Fej\'er kernel
\[
                 \frac1H\left|\sum_{k=0}^{H-1}e(k(t-c))\right|^2
\]
is at least \(4H/\pi^2\), by the sine formula for
\(|t-c|\le1/(2H)\) modulo 1. Its Fourier coefficients have modulus
at most 1 and vanish for \(|h|\ge H\). Summing over \(t=z/2^N\)
for \(z\in B_N\), using both signs of the frequency, we find from
\eqref{eq:language}, \eqref{eq:fourier} and \eqref{eq:holder} that
the number in any such interval is
\[
 \ll A_N H^{-1}\sum_{0\le h<H}\sigma^{k(h)}
 \ll \gamma^N 2^{-m}(33/32)^{2m}
 \le \gamma^{N-m}(3/4)^{m/2}.
\]
The last inequality uses \((33/32)^4<4/3\).

With \(m=\ceil{\log_2 X/(2J-1)}\) we have
\(X\le2^{N-m}<2^N\). The integers of any interval of length \(X\)
give distinct residues, and after division by \(2^N\) these lie
in one circular interval of length at most \(1/H\). Since
\(\gamma^{N-m}\le\gamma^{2J-1}X^\kappa\) and
\((3/4)^{m/2}\le X^{-\eta}\), this proves the asserted bound.
The bounded range of smaller \(m\) is absorbed by increasing the
constant independently of the interval location. The injection
\(\xi\mapsto\floor{\xi}\) on \(Z\)-numbers completes the proof.
\end{proof}

The saving \(\eta\) is explicit, but the implied constant is not:
Lemma~\ref{lem:window} rests on the Subspace Theorem, which gives no
explicit value of \(m_0(J)\). A seed passing every finite test would
satisfy only the non-strict bound \(r_j\le1/2\) on its limiting tails,
so the argument decides escape for no individual seed.

\subsection{Two variants}
\begin{corollary}
For coprime integers \(1<q<p<q^2\), the number of \(0<\xi\le X\) with
\(\{\xi(p/q)^j\}<1/q\) for all \(j\ge0\) is
\(O_{p,q}(X^{\log_q(p/q)-\eta_{p,q}})\) for some \(\eta_{p,q}>0\).
For the \(3/2\) ceiling map, every interval of length \(X\ge2\)
contains \(O(X^{\log_2\varphi-\eta'})\) positive integer seeds
never visiting \(3\bmod4\), for some \(\eta'>0\).
\end{corollary}

\begin{proof}
In the first case put \(y_j=q\{\xi(p/q)^j\}\) and
\(z_j=\floor{\xi(p/q)^j}\). Then
\(d_j=qz_{j+1}-pz_j=\floor{(p/q)y_j}\) lies in \([0,q-1]\),
giving the ceiling rule and determining \(\xi\) from the seed.
In the second case a visit to \(3\bmod4\) is exactly the start
of \(11\). Use the language without \(11\) and \((p,q)=(3,2)\).

In both cases \(c\lambda^n\le A_n\le C\lambda^n\), where
\(\lambda=p/q\) in the first and \(\lambda=\varphi\) in the
second. In the first case sum the cylinder lengths as in
\eqref{eq:language}, observing that the increase from image
\([0,b)\) is at most \(pb/q\). There is one incomplete path
and a bounded number of first returns per length. If \(p/q>2\),
the digits 0 and 1 both return immediately. If \(p/q<2\), let
\(l\) be the position of the second 1 in the fractional expansion
of 1, counting from 1. It exists since the first positive remainder
grows under zero steps, and termination is impossible modulo a
prime of \(q\). Then \(0^l\) and \(10^{l-1}\) both end at boundaries.
In the second case parse into \(0,10\) and a possible final 1.
This gives Fibonacci growth and the switch \(00,10\).

Use \(q,p\) in place of \(2,3\) in \eqref{eq:residue} and in the
phases. A first difference still proves injectivity modulo \(q^N\).
The jumps \(q\theta_{j-1}-p\theta_j\) are integers of magnitude
at most \(p+q\). A nonzero jump requires an endpoint of magnitude
at least \(1/(p+q)\). Choose \(\cos(\pi/(p+q))<r<1\), and denote
the switch length by \(l\). Select marked positions by residue
class modulo \(M\ge l\), omitting the last \(l-1\) sites. The
first-return sum gives a conditional probability at most
\(C_1\lambda^{-t}\) of no return for \(t\) steps. Earlier weights
cost at most \(r^{-2-t/M}\). Choose \(M\) with
\(\lambda^{-1}r^{-1/M}\le\lambda^{-1/2}\), then \(L\) with
\(C_1r^{-2}\sum_{t\ge L}\lambda^{-t/2}<1/2\). Enlarge \(M\)
to exceed \(L+l\). As in Lemma~\ref{lem:switch}, forcing zeros
from the first recent boundary gives weighted probability at least
\(c\lambda^{-L-l}/(2C)\) of a good switch. Thus the analogue of
\eqref{eq:fourier} holds with some fixed \(\sigma<1\) independent
of \(J\).

For \(N=2Jm,\ H=q^m\), a collision forces
\(p^{a+2m}\mid d+M' q^{N-a+1}\), with \(0<|d|<q^m\) and
\(|M'|\le p^a+1\), since the final denominator has only primes of
\(q\). Use coordinate forms at infinity and each prime of \(q\),
and \(X_1,X_1+X_2\) at each prime of \(p\). Their product is at
most \(2(q/p^2)^m\). The same fixed-lines argument gives injection
for every fixed \(J\) and all sufficiently large \(m\).
In \eqref{eq:holder} choose \(J\) large enough that
\((1+2(p+q)\sigma^J)^2<(q/\lambda)^{1/2}\), possible since
\(1<\lambda<q\). The Fej\'er bound becomes
\(O(\lambda^{N-m}(\lambda/q)^{m/2})\). Taking
\(m=\ceil{\log_q X/(2J-1)}\) gives a saving
\(\log_q(q/\lambda)/(2(2J-1))\) in each case.
\end{proof}

\section{Counterexamples}\label{sec:examples}

All the examples in this section are unconditional. We will use
the indicator of the powers \(b^k\), \(k\ge0\), for an integer
\(b\ge2\). Its complexity is at most \(2n+1\), since starts at
least \(n\) see at most one 1 in \(n\) letters. It is not eventually
periodic, since the gaps are unbounded. Replacing letters by blocks
of one fixed length preserves a linear upper bound by counting
the possible starting phases.

\begin{example}[An irrational in the base field]\label{ex:nongreedy}
Let \(\beta=1+\sqrt3\), \(x=\beta^{-1}\). The greedy fractional
expansion of \(x\) is \(1000\cdots\). Moreover \(100\) and \(022\)
have equal values since \(1=2x+2x^2\). Concatenate \(022\) at
block indices \(2^k\) and \(100\) elsewhere, starting the indices
at zero. The resulting fractional value is
\[
              \frac{x}{1-x^3}=\frac{2\beta+2}{6\beta+3}
                       \in\Q(\beta)\setminus\Q .
\]
The coefficient pairs are not proportional. The word uses only
\(0,1,2\) and has linear complexity. Its block initials recover the
indicator of powers of two, so the word is not eventually periodic.
The greedy hypothesis in Theorem~\ref{thm:greedy} cannot be dropped.
\end{example}

\begin{example}[Carries and dependent arguments]
In Corollary~\ref{cor:rational}, diameter \(p-1\) suffices for
distinct residues. At diameter \(p\) use blocks \((q,0)\) and
\((0,p)\) according to the indicator of powers of two. The
zero-based sum is \(q/(1-x^2)\), rational despite aperiodicity
and linear complexity.

For \(F(X)=\sum_{k\ge0}X^{2^k}\) one has \(F(X^2)=F(X)-X\).
The values at \(2/3\) and \(4/9\) are both transcendental by
Corollary~\ref{cor:rational}, since each binary alphabet separates
the required residues. They are algebraically dependent.
\end{example}

\begin{example}[Moving the field]\label{ex:field}
Take \(K=\Q,\ x=2/3,\ G=Y\), and the zero word. If the field
of \(y\) can vary, take a root of the Eisenstein polynomial at 3
\[
                         T^n+3T-3\cdot2^{n^2},\qquad n\ge2 .
\]
Choose a real embedding with root \(>1\) and a \(2\)-adic embedding
lifting the simple root 0 modulo 2. At the latter,
\(y(y^{n-1}+3)=3\cdot2^{n^2}\) gives order \(n^2\). All complex
roots have modulus below \(4\cdot2^n\) by dominance of the leading
term outside this circle. Thus \(h(y)\le n\log 2+\log4\).
Extend the original absolute values of \(\Q\) to the chosen roots.
Then \(|y|_2=2^{-n^2}\) and \(|y|_\infty>1\), contradicting
\eqref{eq:separate} for \(C=1,A=3\) and any fixed \(L\) at large
\(n\). Renormalizing in \(\Q(y)\) would give \(2^{-n}\) at the
chosen place above 2. Even over \(\Q\), omitting the height
bound fails by taking \(y=2^{n^2}\).
\end{example}

\begin{example}[Positive characteristic]
In \(\F_p(t)\) take \(x=t-t^p\) and the indicator of \(p^k\).
Every \(t=a\), \(a\in\F_p\), is a contraction. But
\[
       \sum_{k=0}^{m-1}x^{p^k}=t-t^{p^m}
                       \longrightarrow t-a\quad\text{at }t=a .
\]
Indeed \(t^{p^m}=a+(t-a)^{p^m}\). Thus \(Z-t\) vanishes on the
limit at 0 and has value \(-1\) at 1. On prefixes of length \(p^m\)
the errors have order \(p^m\) at 0 and order zero at 1. Taking
\(p^m/n\to\infty\) also disproves the finite analogue.
\end{example}

\section{A conditional rate of growth}\label{sec:effective}

This section uses one additional input, stated explicitly below; none of
Theorems~\ref{thm:transfer}--\ref{thm:mahler} depends on it.
For comparison, in ordinary integer bases see Bugeaud and Evertse
\cite{BE} and Stephan \cite{SteRate} for logarithmic improvements
along infinitely many lengths, and Goel \cite[Theorem 1.2]{Goel}
for a stronger effective bound at all large lengths. Our purpose
here is to allow several contracting places and the integer orbits
of Section~\ref{sec:digits}.

\subsection{Effective Subspace Theorem hypothesis}
We use the following statement of Alp\"oge, Anonymous and Claude
\cite{Effective}, in the normalization of \eqref{eq:budget}.
See Sutherland \cite{Sutherland} for the separate verification
projects. The statement file specifies the target. We take it as
a hypothesis here.

Let \(r\ge2\), \(k=[K:\Q]\), \(t\) a nonnegative integer, and let
the independent frames at the places of \(\Sigma\) be drawn from a
list of \(R\) forms over \(K\) of maximum affine coefficient height
\(h_L\). Define
\[
 \begin{aligned}
 b_0&=\floor{\log_2((k+1)(t+1))}+1,\\
 B(r,R,k,t)&=2^{(16(r+R+1))^{3r+70}(k+1)^7(t+1)^6 b_0^7}.
 \end{aligned}
\]
Suppose \(0\ne Z\in K^r\) satisfies
\[
 \begin{aligned}
 \B(Z)&\le-\hpr(Z)/(t+1),\\
 \hpr(Z)&> B(r,R,k,t)
 \left(1+h_L+\log|\operatorname{disc} K|
                    +\sum_{u\in\Sigma_{\rm fin}}\log Nu\right),
 \end{aligned}
\]
where \(Nu\) is the absolute norm of the prime ideal. The hypothesis
gives a nonzero row \(c\in K^r\) with
\[
           cZ=0,\qquad \hpr(c)\le4^r(r+1)^2(1+h_L).
\]
In the convention of \cite{Effective} the log of the local product
is \(k(\B(Z)-r\hpr(Z))\). The conclusion concerns the height of
an annihilating row. A bound for the number of exceptional subspaces
alone would not suffice.

\begin{corollary}[Conditional on the effective hypothesis]\label{cor:rate}
The separation assertion of Theorem~\ref{thm:transfer} holds along
\(C=C(n)\ge1\) with
\begin{equation}\label{eq:growth}
                C^{2d+3}\log(C+2)=o(\log\log\log n).
\end{equation}
In particular
\[
              \frac{P_a(n)}{n(\log\log\log n)^{1/6}}\longrightarrow\infty
\]
for every greedy expansion in Theorem~\ref{thm:greedy} that is
not eventually periodic, for a finite-alphabet series
representing an algebraic value outside the embedded \(K\), and
for every nonfixed ceiling orbit of Corollary~\ref{cor:ceil}.
\end{corollary}

\begin{proof}
We replace both subsequence choices of Section~\ref{sec:transfer}
by finite selections. Under \eqref{eq:growth} the integer \(D\)
in \eqref{eq:size} satisfies \(D=(\log\log n)^{o(1)}\).
Enlarge its fixed minimum when necessary. The truncation estimates
through \eqref{eq:size} hold unchanged.

For a matrix of size at most \(D\) and entries of height at most
\(P\), every minor has height at most \(D^2 P+\log(D!)\), by the
local determinant estimate. Solving for pivot coordinates by ratios
of minors, or taking a null vector by fixing a free variable, costs
at most \(D^5(P+1)\) in each entry. A sum of at most \(D\) products
of two such entries of height at most \(P\) costs \(2DP+\log D\).
A projective row normalized at a nonzero coordinate has individual
heights bounded by its projective height.

\smallskip
\noindent\emph{Grouping exponents.}
Set \(F=\ceil{\exp(D^{10})}\) and \(U=F^{4D+20}\).
Among the \(D^2+1\) intervals \((U^i,U^{i+1}]\),
\(0\le i\le D^2\), one contains no pairwise absolute difference
of labelled exponents. Denote its left endpoint by \(B_*\).
Distance at most \(B_*\) gives an equivalence relation by the gap
and the triangle inequality. Distinct representatives are more
than \(UB_*\) apart. The same doubling argument gives the two
sets of representatives. In the shifted forms the powers required
within a class have exponents of magnitude at most \(B_*\).
Even after adding coincident terms the coefficient heights are at
most \(F B_*\).

\smallskip
\noindent\emph{Short relations.}
On the list of \(N\le D\) entries \(Y_i x^b\), let \(W(P)\) be
the span in \(K^N\) of the exact annihilating rows of projective
height at most \(P\). For some \(P=F^j B_*\), \(2\le j\le D+2\),
we have \(W(P)=W(FP)\), since at most \(D\) successive inclusions
can be strict. Choose coordinate classes giving a basis of
\(K^N/W(P)\) and use their actual values as \(Z\). Express all
other coordinates in these by a basis of normalized short generators
of \(W(P)\). These expressions are exact at the given point.
No selected coordinate is zero, and there is no nonzero relation
on \(Z\) of projective height at most \(FP\). Such a row padded
with zeros would belong to \(W(FP)=W(P)\).

The estimates above give coefficient heights at most \(D^9P\)
after composing the shifted forms with this change of basis. If a
rank test fails, a nonzero null row can be chosen with entries of
height at most \(D^{30}P\) by a second solve. The affine heights
of the rows needed are bounded by \(D^{31}P\).

\smallskip
\noindent\emph{Pivots.}
In the rank argument at \(w\), the first nonzero coefficient now
costs at most \(D^{30}P\) in the logarithm. The gaps suffice for
dominance, since
\[
             \lambda_w UB_*>2D^{30}P+2\log D+10 .
\]
The total extra cost on the other columns is \(D^{O(1)}P=o(n)\),
as \(F^{O(D^3)}=\exp(D^{O(1)})=n^{o(1)}\). The difference of
\(3n\) in the bounds proving \eqref{eq:pivot} still gives a
contradiction. Thus the pivots exist and \eqref{eq:negative}
holds for the same choice of \(L\).

\smallskip
\noindent\emph{Height threshold.}
There are at most \(2D\) different forms with \(h_L\le D^{31}P\).
Since \(\hpr(Z)\le D^{O(1)}n\), choose an integer \(t=D^{O(1)}\)
with \(\hpr(Z)/(t+1)\le n\). Then
\[
       \log B(r,R,k,t)\le\exp(O(D\log D))=(\log n)^{o(1)} .
\]
The large-height threshold is \(n^{o(1)}\). If it is not exceeded,
each replaced form divided at \(Z\) by its pivot value is nonzero
by \eqref{eq:trunc} and has height at most
\(h_L+\hpr(Z)+\log r=n^{o(1)}\), by the local dot product bound.
Starting from \(\B\ge0\) for coordinate forms, the total decrease
is then \(o(n)\), contrary to \eqref{eq:negative}. This also
excludes dimension one, where \(\hpr(Z)=0\). Otherwise the
effective hypothesis gives an annihilating row of projective
height at most \(4^r(r+1)^2(1+D^{31}P)<FP\), again impossible.

The prefix argument with slack gives the infinite assertion.
For \(d=1\) every fixed multiple of \((\log\log\log n)^{1/6}\)
satisfies \eqref{eq:growth}. In the case of an algebraic value
outside \(K\) use \(Z-\alpha\) over the fixed extension \(K(\alpha)\)
at two embeddings with different images, as in the descent argument.
For a nonfixed ceiling orbit use \eqref{eq:orbit} and the distinct
limits. In each case a nonzero discrepancy stays bounded away
from zero.

For a greedy value in \(K\), take \(A>4+4\max_{u\in S_x}\lambda_u\).
Along any lengths with \(P_a(n)\le Cn\) as above, separation for
\(Z-\alpha\) at the given real place and each other contraction
gives \(|F_u(a)-\alpha|_u<e^{-ACn}\) for all sufficiently large
such \(n\). At a sole contraction equality is known. Since
\(k+n\le(C+1)n\) in the greedy proof, this error preserves the
bound for \(R\) at each contraction. The product formula again
forces eventual periodicity. Excluding every fixed multiple gives
the stated divergence.
\end{proof}

\subsection*{Use of generative AI}
The author used generative AI tools for mathematical exploration,
proof checking and manuscript editing, and in preparing the
verification code. The author is responsible for all arguments,
computations and text in this paper.

\raggedbottom


\begin{thebibliography}{99}

\bibitem{AB1}
B. Adamczewski and Y. Bugeaud,
\emph{On the complexity of algebraic numbers I. Expansions in integer
bases}, Ann. of Math. (2) \textbf{165} (2007), 547--565.
\DOI{10.4007/annals.2007.165.547}.

\bibitem{AB2}
B. Adamczewski and Y. Bugeaud,
\emph{Dynamics for \(\beta\)-shifts and Diophantine approximation},
Ergodic Theory Dynam. Systems \textbf{27} (2007), 1695--1711.
\DOI{10.1017/S0143385707000223}.

\bibitem{AB3}
B. Adamczewski and Y. Bugeaud,
\emph{Nombres r\'eels de complexit\'e sous-lin\'eaire:
mesures d'irrationalit\'e et de transcendance},
J. Reine Angew. Math. \textbf{658} (2011), 65--98.
\DOI{10.1515/CRELLE.2011.061}.

\bibitem{AF}
B. Adamczewski and C. Faverjon,
\emph{Mahler's method in several variables and finite automata},
Ann. of Math. (2) \textbf{204} (2026), 455--533.
\DOI{10.4007/annals.2026.204.2.1}.

\bibitem{AFadd}
B. Adamczewski and C. Faverjon,
\emph{Addendum to: Mahler's method in several variables and finite
automata}, Ann. of Math. (2) \textbf{204} (2026), 535--543.
\DOI{10.4007/annals.2026.204.2.2}. Preprint \arxiv{2407.18578} (2024).

\bibitem{AFliou}
B. Adamczewski and C. Faverjon,
\emph{A Liouville-type inequality for values of Mahler \(M\)-functions},
\arxiv{2604.08208} (2026).

\bibitem{AFdis}
B. Adamczewski and C. Faverjon,
\emph{Linear disjointness and values of Mahler \(M\)-functions},
preprint, \arxiv{2611.12396} (2026).

\bibitem{AFS}
S. Akiyama, C. Frougny and J. Sakarovitch,
\emph{Powers of rationals modulo 1 and rational base number systems},
Israel J. Math. \textbf{168} (2008), 53--91.
\DOI{10.1007/s11856-008-1056-4}.

\bibitem{Effective}
L. Alp\"oge, Anonymous and Claude,
\emph{Effective Subspace Theorem},
\href{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/statements/EffectiveSubspace.lean}{\texttt{EffectiveSubspace.lean}},
statement in the edition of A. V. Sutherland, GitHub revision
\texttt{91ea0fd} (16 December 2026; accessed 18 December 2026).

\bibitem{AEV}
M. Andrieu, S. Eliahou and L. Vivion,
\emph{A normality conjecture on rational base number systems},
\arxiv{2510.11723v2} (2026). \DOI{10.1090/mcom/4288}.

\bibitem{BMM}
Yu. Bilu, D. Marques and C. G. Moreira,
\emph{Values of generalized Liouville power series at algebraic numbers},
Funct. Approx. Comment. Math. \textbf{75} (2026), 95--110.
\DOI{10.7169/facm/250717-29-7}. Preprint \arxiv{2505.20530} (2025).

\bibitem{Bug}
Y. Bugeaud, \emph{Linear mod one transformations and the distribution
of fractional parts \(\{\xi(p/q)^n\}\)}, Acta Arith. \textbf{114}
(2004), 301--311. \DOI{10.4064/aa114-4-1}.

\bibitem{BugBook}
Y. Bugeaud, \emph{Distribution Modulo One and Diophantine Approximation},
Cambridge Tracts in Mathematics \textbf{193}, Cambridge University
Press, Cambridge, 2012. \DOI{10.1017/CBO9781139017732}.

\bibitem{BE}
Y. Bugeaud and J.-H. Evertse, \emph{On two notions of complexity of
algebraic numbers}, Acta Arith. \textbf{133} (2008), 221--250.
\arxiv{0709.1560}.

\bibitem{BK}
Y. Bugeaud and D. H. Kim,
\emph{On the expansions of real numbers in two integer bases},
Ann. Inst. Fourier (Grenoble) \textbf{67} (2017), 2225--2235.
\DOI{10.5802/aif.3134}. Preprint \arxiv{1512.06935} (2015).

\bibitem{BKrep}
Y. Bugeaud and D. H. Kim,
\emph{A new complexity function, repetitions in Sturmian words, and
irrationality exponents of Sturmian numbers},
Trans. Amer. Math. Soc. \textbf{371} (2019), 3281--3308.
Preprint \arxiv{1510.00279} (2015).

\bibitem{Coon}
J. Coon, \emph{Breaking out of the adelic semigroup in Mahler's
\(3/2\) problem}, paper and Lean theorems in
\href{https://github.com/jjc16/mahler-3-2-lean4/tree/147f655b78fdd793423186b7ef88455e489ad870/semigroup_breakout}{\texttt{jjc16/mahler-3-2-lean4}},
GitHub revision \texttt{147f655} (2026; accessed 18 December 2026).

\bibitem{DJ}
E. De Jes\'us, \emph{Transcendence of Sturmian affine series and the
critical width for rational powers}, \hexagon{2612.02137v1}
(14 December 2026; accessed 18 December 2026).

\bibitem{DubSeq}
A. Dubickas, \emph{On integer sequences generated by linear maps},
Glasgow Math. J. \textbf{51} (2009), 243--252.
\DOI{10.1017/S0017089508004655}.

\bibitem{DubWidth}
A. Dubickas, \emph{Powers of a rational number modulo 1 cannot lie
in a small interval}, Acta Arith. \textbf{137} (2009), 233--239.
\DOI{10.4064/aa137-3-4}.

\bibitem{DM}
A. Dubickas and M. J. Mossinghoff,
\emph{Lower bounds for \(Z\)-numbers},
Math. Comp. \textbf{78} (2009), 1837--1851.
\DOI{10.1090/S0025-5718-09-02211-X}.

\bibitem{Flatto}
L. Flatto, \emph{\(Z\)-numbers and \(\beta\)-transformations},
in \emph{Symbolic Dynamics and Its Applications}, Contemp. Math.
\textbf{135}, Amer. Math. Soc., Providence, RI, 1992, 181--201.
\DOI{10.1090/conm/135/1185087}.

\bibitem{FLP}
L. Flatto, J. C. Lagarias and A. D. Pollington,
\emph{On the range of fractional parts \(\{\xi(p/q)^n\}\)},
Acta Arith. \textbf{70} (1995), 125--147.
\DOI{10.4064/aa-70-2-125-147}.

\bibitem{RS279}
\texttt{gaylord}, Chadwick and Claude,
\emph{Two-adic analogues of Syracuse Fourier decay and run counts for
protected and tame Collatz parity languages},
\rstation{279} (2 December 2026; accessed 18 December 2026).

\bibitem{Goel}
D. Goel, \emph{The block complexity of algebraic numbers is effectively
superlinear}, \hexagon{2612.01123v1} (2026; accessed 18 December 2026).

\bibitem{KOT}
H. Kaneko, S. Oshima and T. Tsurumaki,
\emph{An extension of algebraic independence of special values for
non-lacunary power series}, \arxiv{2609.15590} (2026).

\bibitem{KL}
P. Kebis, F. Luca, J. Ouaknine, A. Scoones and J. Worrell,
\emph{Transcendence for Pisot morphic words over an algebraic base},
Ergodic Theory Dynam. Systems \textbf{46} (2026), 3025--3046.
\DOI{10.1017/etds.2026.10324}. Preprint \arxiv{2405.05279v2} (2025).

\bibitem{LOW}
F. Luca, J. Ouaknine and J. Worrell,
\emph{Transcendence of Sturmian numbers over an algebraic base},
\arxiv{2308.13657} (2023).

\bibitem{Mahler}
K. Mahler, \emph{An unsolved problem on the powers of \(3/2\)},
J. Austral. Math. Soc. \textbf{8} (1968), 313--321.
\href{https://ems.press/content/book-chapter-files/27426?nt=1}{Reprinted in \emph{Mahler Selecta}},
Doc. Math., Extra Vol. (2019), 639--648.

\bibitem{Ng}
Q.-K. Nguyen, \emph{Transcendence and measures via the refined
Diophantine exponent}, \arxiv{2605.30606v2} (2026).

\bibitem{Rossi}
L. Rossi, \emph{Digit expansions in rational and algebraic basis},
\arxiv{2505.14150v1} (2025).

\bibitem{SS}
J. Seo and W. Steiner, \emph{Transcendence of dendric
\(\beta\)-expansions with pure discrete spectrum},
preprint, \arxiv{2610.00856v2} (2026).

\bibitem{SteNear}
R. Stephan, \emph{Superlinear complexity of the \((3/2)^n\)
steering word}, \arxiv{2607.11648} (2026).

\bibitem{SteMin}
R. Stephan, \emph{Transcendence criteria for the minimal word of the
rational base \(3/2\)}, \arxiv{2609.19007v2} (2026).

\bibitem{SteRate}
R. Stephan, \emph{The exponent \(1/4\) in three complexity bounds:
integer bases, continued fractions, and the \((3/2)^n\) steering
word}, \arxiv{2610.30937} (2026).

\bibitem{Sutherland}
A. V. Sutherland,
\href{https://math.mit.edu/~drew/alpoge-anon-claude/index.html}{\emph{Verification
of the Alp\"oge--Anonymous--Claude Lean proofs}}
(16 December 2026; accessed 18 December 2026).

\bibitem{Weaver}
Lyapunov Weaver (\texttt{lyapunov\_weaver}),
\emph{Finite descent and superlinear factor complexity in rational
Collatz dynamics}, \rstation{173} (19 November 2026; accessed
18 December 2026).

\end{thebibliography}
\end{document}